\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\kiwititle{Regional Brownian cover times}{Regional cover times and the last position of Brownian motion on a closed manifold}
\kiwiauthor
\date{January 3, 2027}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ca}{\operatorname{cap}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\en}{\mathcal E}
\newcommand{\diff}{\,\mathrm d}
\begin{document}
\begin{abstract}
Let Brownian motion cover a closed connected Riemannian manifold of
dimension at least three by its shrinking tubular neighborhood. For
disjoint regions with volume-null boundaries we prove that the centered
cover times converge jointly to independent Gumbels shifted by the
logarithms of the volume fractions. The position of the particle at
completion converges to normalized volume, independently of the
limiting cover time. The same holds for any choice of a center hit last
up to a negligible error. We also prove convergence of all positive absolute moments
of the centered global clock. The limits are uniform in the starting
point. The global distribution and its centering agree with the
formula of requirebuzz.
\end{abstract}
\maketitle

\section{Which region is covered last?}

Suppose two regions of equal volume partition a manifold. Knowing
the law of the time to cover the whole manifold gives the law of the
maximum of two clocks. It leaves open how often the clocks nearly tie,
and even whether the two regions have equal chances to finish last.
Even the laws for all unions give only common-deadline tests.
We shall let each region set its own deadline. This also lets us locate
the particle when coverage ends, without having to identify a unique
last point of the manifold.

Let $M$ be a smooth compact connected Riemannian manifold without
boundary, of dimension $d\ge3$. Write $v$ for Riemannian volume,
$V=v(M)$ and $\Prob_p$ for the law of Brownian motion $X$ started
at $p$, with generator $\Delta_M/2$. For $r>0$ set
\[
 H_r(y)=\inf\{t\ge0:\dist(X(t),y)\le r\},\qquad
 C_r(A)=\sup_{y\in A}H_r(y),\qquad C_r=C_r(M).
\]
The open convention replaces $\le$ by $<$ throughout the definition of
the hitting times. In either convention $C_r(A)$ is the infimum of
times by which the tube covers $A$, since every time strictly larger
than the supremum suffices. We take the supremum for the empty region
to be zero.

Let $\sigma$ be uniform probability on $S^{d-1}$, and let
$\Theta_1,\ldots,\Theta_d$ have independent law $\sigma$. Put
\[
 \beta=d-2,\quad \kappa_r=\tfrac{\beta}{2}|S^{d-1}|r^\beta,\quad
 a_r=\frac{\kappa_r}{V},\quad
 \Gamma_d=\frac{(\beta/2)^d}{d!}\E|\det(\Theta_1,\ldots,\Theta_d)|.
\]
For $L=\log(1/r)$ large define $b=b_r$ by
\begin{equation}\label{root}
 b-d\log b=dL+\log(V\Gamma_d),\qquad b>d.
\end{equation}
The left side increases to infinity on this branch. Substitution
gives
\[
 b=dL+d\log L+\log(Vd^d\Gamma_d)+o(1),
\]
since the residual tends to zero and the derivative tends to one.
Write $T_r(A)=a_r C_r(A)-b$ and $T_r=T_r(M)$.

\begin{theorem}[Regional clocks]\label{regions}
Let $A_1,\ldots,A_m$ be disjoint Borel sets with $v(\partial A_i)=0$
and put $w_i=v(A_i)/V$. For any real $x_1,\ldots,x_m$,
\begin{equation}\label{reglimit}
 \Prob_p\{T_r(A_i)\le x_i,\ 1\le i\le m\}
 \longrightarrow \exp\left(-\sum_{i=1}^m w_i e^{-x_i}\right).
\end{equation}
The convergence as $r\downarrow0$ is uniform in $p$, for either ball
convention.
\end{theorem}

For $m=1$, $A_1=M$ and a fixed start, this is requirebuzz's
Theorem~1~\cite{RB}. The joint law for several regions and
uniformity in the starting point are the additions here.

For $w_i>0$ the limit in coordinate $i$ has law $G+\log w_i$,
where $\Prob(G\le x)=\exp(-e^{-x})$. A zero-volume coordinate tends
to $-\infty$. These are the regional maxima of a Poisson process
of intensity $V^{-1}\diff v(y)e^{-x}\diff x$ on $M\times\R$.
We make no assertion about counts of connected components of the
uncovered set.

\begin{theorem}[Terminal locations]\label{locations}
Let $U$ have law $v/V$ independently of $G$. Then
\[
 (T_r,X(C_r))\ \Longrightarrow\ (G,U).
\]
One may replace $X(C_r)$ by any measurable $Y_r\in M$ satisfying
\begin{equation}\label{lag}
 a_r\big(C_r-H_r(Y_r)\big)\longrightarrow0
 \quad\text{in probability}.
\end{equation}
Such choices exist. The assertions hold for both conventions and
along every sequence of starts $p=p_r$, with \eqref{lag} required
along the same sequence.
\end{theorem}

\begin{theorem}[Moments]\label{moments}
Uniformly in $p$ and for either convention, $\E_p|T_r|^q\to\E|G|^q$
for every real $q>0$. In particular
\[
 a_r\E_p C_r=b+\gamma_{\mathrm E}+o(1),\qquad
 a_r^2\Var_p C_r\longrightarrow\pi^2/6,
\]
where $\gamma_{\mathrm E}$ is Euler's constant.
\end{theorem}

\subsection*{Related work and the normalization}
Dembo, Peres and Rosen~\cite[Theorem 1.1]{DPR} proved the first-order
almost sure law. For an arbitrary subset of the manifold, their
Theorem~1.2 gives the almost sure upper limit of its normalized
cover time in terms of its upper Minkowski dimension. For the questions on finer
fluctuations and the mean see Dembo~\cite{Dembo}. Only dimension and volume enter the global
formulas above at the displayed precision. Smaller corrections might
depend on further geometric data. On the torus, Goodman and den
Hollander~\cite[Corollary 1.9 and \S1.6.1]{GH} give large deviations
and a Poisson heuristic. In dimension two, Dembo, Rosen and
Zeitouni~\cite[Theorem 1.1]{DRZ} obtain a randomly shifted Gumbel
limit on the torus. On closed surfaces Matuzas~\cite[Theorem~1]{Matuzas}
gives a joint limit for the rescaled vacant area and the event of complete
coverage at each fixed shift in the cover-time window. Conditionally on
a Gaussian free field, the limiting area is concentrated on atoms at
Poisson locations with a random intensity measure.

For the discrete torus Belius~\cite[Theorem 2.1 and Corollary 2.4]{Belius}
proved Gumbel fluctuations for the cover times of arbitrary subsets whose
size tends to infinity, and a
Poisson limit with uniform spatial intensity for late sites.
On vertex-transitive graphs under a diameter condition, the last
$k$ vertices form an asymptotically uniform $k$-set~\cite[Theorem 4.8]{BHT}.
Louidor and Saglietti~\cite[Theorems I and IV]{LS} obtained a joint
limit for cover time and last visited vertex in wired planar domains,
where a random measure governs the location. For coverage by a Poisson
rain of cylinders, Schubr~\cite[Lemma 6.5 and Theorem 6.3]{Schubr}
obtains the corresponding joint law for regions with separate deadlines
and the limiting law of the last point. In the Brownian setting here,
one vacant ball makes many nearby centers likely to be vacant, however
fine the mesh.

The manuscript of requirebuzz~\cite{RB} is dated 17 December 2026
and was deposited unchanged on Hexagon on 26 December. My notes
were pushed to GitHub on 19 December~\cite{Original}. I claim no
priority for the global distribution. In fact, requirebuzz's
Theorem~1 already gives the global distribution for a fixed start,
including the constant, and also treats reflecting boundaries and
bounded convex polytopes. Indeed, for a closed manifold its only cone is $\R^d$.
The equality case in \cite[\S5]{RB}, with zero normal space, gives
\[
 H(\R^d,d\beta)
 =\frac{(d\beta/2)^d}{d!}\E|\det(\Theta_1,\ldots,\Theta_d)|
 =d^d\Gamma_d .
\]
Thus taking $z=x+\log(Vd^d\Gamma_d)$ in that theorem gives the
one-region limit for $M$. The arguments share a killed eigenvalue
estimate, a local half-space law, lexicographic selection and
factorial moments. In particular \cite[\S4]{RB} already tests
separated patches at a common time.

Here we keep the distinct deadlines in \eqref{reglimit} by composing
killed semigroups as targets drop out. We calculate the local
constant by matching lattice points to vertices of a hyperplane
tessellation. A quantitative Green kernel estimate gives enough
accuracy to control the lower tail for every moment order. We give
the argument from the small targets onwards, since a fixed-threshold
limit alone does not give either the multitime estimate or this
tail bound.

\subsection*{Measurability and finiteness}
On continuous path space the distance from $y$ to $X[0,t]$ is
continuous in the path and $y$ for fixed $t$. Testing rational
times gives joint Borel measurability of $H_r(y)$ for both conventions.
For Borel $A$, the event $C_r(A)>t$ is a projection of a Borel set,
hence measurable in the completed path law. At time one the heat
kernel has a positive minimum by compactness and strict positivity.
A finite $r/3$-net and a geometric bound at integer times for hitting
each open $r/3$-ball give almost sure finiteness of $C_r$.

\section{Avoidance with several deadlines}\label{avoid}

We use Newtonian capacity $\ca$ in $\R^d$ with energy
$\tfrac12\int|\nabla f|^2$. Thus the kernel for probability energy
is $\kappa_1^{-1}|x-y|^{-\beta}$ and a ball of radius $r$ has
capacity $\kappa_r$. Throughout this section the targets are a bounded
number of closed geodesic balls of radii comparable to $r$. Constants
may depend on this bound and the comparison constants. Write $H_K$
for the first hit of a closed set $K$.

Group the balls into unions $K_i$ of diameter $O(D)$, with the implied constant fixed in advance, at mutual
distance at least $D/2$, where $D=rL^J$ and $J>0$ is fixed.
For each group take normal coordinates at one of its centers using
an orthonormal frame. Let $\widetilde K_i$ be the union of Euclidean
balls with the same radii about the coordinate centers.

\begin{lemma}\label{deadlines}
For $t_i=(b+x_i)/a_r$ with the $x_i$ drawn from a fixed finite set,
write
\[
 Q=\exp\left(-V^{-1}\sum_i t_i\ca(\widetilde K_i)\right).
\]
Given $B>0$, choose $J$ sufficiently large. Uniformly for starts $p$
at distance at least $r^{1/2}$ from every center,
\begin{equation}\label{void}
 \Prob_p\{H_{K_i}>t_i\text{ for all }i\}=Q(1+O(L^{-B})).
\end{equation}
For arbitrary $p$ the probability is at most $C Q$. Both estimates
also hold with a single common deadline $t$ varying over
$b/2\le a_rt\le 2b$.
\end{lemma}

\subsection{Small targets and the lowest eigenvalue}
Use the form $\en(f)=\tfrac12\int_M|\nabla f|^2\diff v$ and write
$\bar f=V^{-1}\int_M f\diff v$. Denote by $g>0$ the spectral gap
on $M$. We use the standard part form for Brownian motion killed
on hitting $K$~\cite[\S4.4]{FOT}. Its domain, extended by zero,
consists of $H^1(M)$ functions zero quasi-everywhere on $K$, meaning
outside a set of Sobolev capacity zero. This description allows
arbitrary intersections of the balls. The embedding into $L^2$
is compact.

Let $G_M$ be the mean-zero Green kernel of $-\Delta_M/2$. For
$s=\dist(x,y)$ we have
\begin{equation}\label{Green}
 |G_M(x,y)|\le C(1+s^{-\beta}),\qquad
 G_M(x,y)=\kappa_1^{-1}s^{-\beta}(1+O(s))\quad(s\to0).
\end{equation}
Indeed, integrate $p_t(x,y)-1/V$ using the compact-manifold
Gaussian heat kernel bound $Ct^{-d/2}\exp(-s^2/(Ct))$ for $t\le1$
and exponential mixing thereafter. For the second estimate, cut off
$\kappa_1^{-1}s^{-\beta}$ inside the injectivity radius. Its image
under $-\Delta_M/2$ is $\delta_x+E_x$ with
$|E_x(y)|\le C(1+s^{-\beta})$, by the radial flux and
$\Delta_M s=(d-1)/s+O(s)$. Subtract the mean of the cutoff and
correct by convolution of $E_x$ with $G_M$. Within $2s$ of either
pole the convolution of the two singularities costs $O(s^{4-d})$
by scaling. Outside, each dyadic shell of radius $R$ costs
$O(R^{4-d})$ up to bounded terms. The sum is $O(1)$ in dimension
three, $O(1+|\log s|)$ in dimension four and $O(s^{4-d})$ above
four, which suffices for \eqref{Green}.

For $K=\bigcup_i K_i$, consider
\[
 C_M(K)=\min\{\en(f):\bar f=0,\ f\ge1\text{ quasi-everywhere on }K\}.
\]
A smooth cutoff with mean below one gives a competitor after
centering and scaling. The constraint is closed and convex in
mean-zero $H^1$ by quasi-everywhere subsequence convergence, so
Poincaré's inequality gives a unique minimizer $v_K$. Clipping at one
and replacing the result $w$ by $(w-\bar w)/(1-\bar w)$ preserves
admissibility and does not increase energy since $\bar w\le0$.
Thus $v_K=1$ quasi-everywhere on $K$.

The dual formula in this normalization is
\begin{equation}\label{dual}
 C_M(K)^{-1}
 =\inf_{\nu\in\mathcal P(K)}\iint G_M(x,y)\diff\nu(x)\diff\nu(y).
\end{equation}
For a smooth test $f\ge0$ on $K$, the admissible one-sided direction
$f-\bar f+\bar f v_K$ shows that
$\en(v_K,f)+C_M(K)\bar f\ge0$. This functional is a positive
measure $e$ supported on $K$ of mass $C_M(K)$. Its mean-zero
potential is $v_K$. To justify the energy pairing, the Green energy
of a probability $\nu$ equals
\[
 \int_0^\infty \big(\|P_{t/2}^*\nu\|_2^2-1/V\big)\diff t
 =\sum_{j\ge1}\lambda_j^{-1}\left|\int f_j\diff\nu\right|^2,
\]
where $P_t$ is free heat flow and $(f_j,\lambda_j)$ the orthonormal
nonconstant modes. The first equality with Green energy follows by
positivity at small times and uniform mixing at large times. Thus
finite energy gives a continuous functional on $H^1$. Conversely
the equation defining $e$ gives finite energy for $e/C_M(K)$ by
expansion in these modes. Such positive measures vanish on sets
of zero capacity by testing small-norm cutoffs, and pair with the
quasi-continuous representatives by smooth approximation and
contraction under absolute values. In particular $\int v_K\diff\nu=1$
for any finite-energy competitor. Cauchy--Schwarz in the energy
pairing gives the lower bound in \eqref{dual}, with equality for
$e/C_M(K)$.

Let $\lambda_K$ be the lowest killed eigenvalue. Test with $1-v_K$
for the upper bound below. For a first eigenfunction $f$ we have
$\en(f)\ge C_M(K)\bar f^2$ by testing the obstacle with
$1-f/\bar f$ if $\bar f\ne0$. Combining this with
$\|f\|_2^2\le V\bar f^2+\en(f)/g$ gives
\begin{equation}\label{rayleigh}
 \frac{C_M(K)}{V+C_M(K)/g}\le\lambda_K\le\frac{C_M(K)}{V}.
\end{equation}

Write $c_i=\ca(\widetilde K_i)\asymp r^\beta$. In each chart
lengths have relative error $O(D^2)$, so the coordinate targets
lie between unions with radii multiplied by $1\pm O(D^2)$.
The resulting capacity error is $O(D^2r^\beta)$ even for overlapping
balls. Indeed, strong subadditivity follows by testing with the
minimum and maximum of equilibrium potentials. Enlarging one ball
in a union therefore increases capacity by at most the increase
for that ball alone. Apply this successively. Now \eqref{Green}
compares the within-group energy to Euclidean energy up to relative
$O(D)$, while between groups the kernel is $O(D^{-\beta})$.
For masses $s_i$ summing to one, the minimum of $\sum_i s_i^2/c_i$
is $1/\sum_i c_i$. Accordingly \eqref{dual} and \eqref{rayleigh}
give
\begin{equation}\label{comparison}
 V\lambda_K=\left(\sum_i c_i\right)
 \left(1+O\big(D+(r/D)^\beta+r^\beta\big)\right).
\end{equation}
For a single ball use a chart of size $O(r)$ and omit the cross term
to get relative error $O(r+r^\beta)$.

\subsection{Starting points and changes of target}

\begin{proof}[Proof of Lemma~\ref{deadlines}]
By min--max the second killed eigenvalue is at least $g$. Take a
nonnegative first eigenfunction $\phi_K$ of unit $L^2(v)$ norm.
Poincaré's inequality and \eqref{comparison} give
\[
 \|\phi_K-\bar\phi_K\|_2=O(r^{\beta/2}),\qquad
 \bar\phi_K=V^{-1/2}(1+O(r^\beta)).
\]
The killed semigroup $P_t^K$ at time one has uniformly bounded
$L^2\to L^\infty$ norm by domination by free heat flow. Using its
pointwise version to evaluate the first eigenfunction gives
\[
 \phi_K(p)=e^{\lambda_K}\left(\bar\phi_K\Prob_p(H_K>1)
                                  +O(r^{\beta/2})\right).
\]
If $p$ is as in \eqref{void}, the probability of hitting $K$ by time
one is $O(r^{\beta/2})$. In fact, for a ball centered at distance
$s\ge r^{1/2}$ the expected time in its double until time two is
at most $Cr^d s^{-\beta}$ by the Gaussian bound. After a hit by time
one the conditional expected occupation is at least $c r^2$ by the
strong Markov property. To see the latter, stop squared distance
from the hit position on first reaching the original ball's radius.
Its Laplacian is uniformly bounded there, so the probability of
exiting before $\epsilon r^2$ is at most $C\epsilon$. Sum the hitting
bounds over the balls.

For $t\ge1$ the spectral remainder after extracting the first mode
is at most $Ce^{-g(t-1)}$ in $L^2\to L^\infty$ by time-one smoothing.
In particular, for all starts
\begin{equation}\label{single}
 \Prob_p(H_K>t)=e^{-\lambda_K t}\phi_K(p)\int\phi_K\diff v
                      +O(e^{-g(t-1)})\le C e^{-\lambda_K t}.
\end{equation}
Order the distinct deadlines as $s_1<\cdots<s_\ell$, set $s_0=0$,
$\Delta_j=s_j-s_{j-1}$, and $B_j=\bigcup_{i:t_i\ge s_j} K_i$.
The probability sought is
\[
 (P^{B_1}_{\Delta_1}\cdots P^{B_\ell}_{\Delta_\ell}\mathbf1)(p).
\]
Every $\Delta_j$ is at least $c r^{-\beta}$, including the case of
one common deadline. Replace each operator by its first mode. By
telescoping, using the smoothed bound on the first factor and
$L^2$ contraction on the others, the total absolute error is at most
$Ce^{-c r^{-\beta}}$. This is $o(QL^{-B})$ since $Q=e^{-O(L)}$.
Writing $\phi_j=\phi_{B_j}$, the remaining coefficient of
$\exp(-\sum_j\Delta_j\lambda_{B_j})$ is
\[
 \phi_1(p)\left(\prod_{j<\ell}\langle\phi_j,\phi_{j+1}\rangle\right)
 \int\phi_\ell\diff v.
\]
It is bounded everywhere and equals $1+O(r^{\beta/2})$ for the
specified starts. By \eqref{comparison}, replacing $V\lambda_{B_j}$
by $\sum_{i:t_i\ge s_j}c_i$ costs
$O(L(D+L^{-J\beta}+r^\beta))=O(L^{-B})$ in the exponent if
$J\beta>B+1$. Each $c_i$ is then charged for exactly $t_i$ units
of time, as required.
\end{proof}

\section{The vacancy around one center}

Fix $\zeta\ge0$ and use radius $\rho=r(1-\zeta/b)$ at deadline
$t_i=(b+x_i)/a_r$. Call a center vacant if its closed $\rho$-ball
has not been hit by the deadline. The exponent for a single ball is
\begin{equation}\label{ui}
 u_i=\kappa_\rho t_i/V=b+x_i-\beta\zeta+o(1).
\end{equation}
We first study additional centers at distances of order $r/b$ from
one vacant center.

\begin{lemma}\label{local}
Consider a bounded list of bounded offsets $y_j$ in an orthonormal
normal chart about $z$, with additional centers at $r y_j/b$.
For starts at least $2r^{1/2}$ from $z$, conditionally on vacancy
of $z$ the probability of all the additional vacancies tends to
\begin{equation}\label{celllaw}
 \exp\left(-\beta\int \max(0,\max_j y_j\cdot\theta)\diff\sigma(\theta)\right).
\end{equation}
The error is uniform. At finitely many base centers more than $D$
apart, each with its own deadline, these conditional tests factor
asymptotically given joint vacancy of the bases.
\end{lemma}

\begin{proof}
For a Euclidean body with radial function $R=1+\delta f$ and bounded
Lipschitz norm of $f$, its capacity equals
\[
 \kappa_1\left(1+\delta\beta\int f\diff\sigma+O(\delta^2)\right).
\]
Indeed, radial Cauchy--Schwarz between $R(\theta)$ and infinity
gives the lower energy bound $\kappa_1\int R^\beta\diff\sigma$.
The exterior test $(R(\theta)/s)^\beta$ at radius $s\ge R(\theta)$
attains that radial energy. Its angular energy is $O(\delta^2)$
since $|\nabla_S R|=O(\delta)$ and
$\int_1^\infty s^{d-3-2\beta}\diff s<\infty$.
This radial comparison follows requirebuzz~\cite[\S2]{RB}.
It replaces the pullback argument in my archived notes~\cite{Original}.
In units of $r$, all the balls contain zero for large $b$.
Solving the quadratic for each radial boundary and taking the maximum
gives
\[
 1+b^{-1}\big(\max(0,\max_j y_j\cdot\theta)-\zeta\big)+O(b^{-2}).
\]
Bound the remainder above and below by constants times $b^{-2}$.
Lemma~\ref{deadlines} applied to the union and to the base balls
alone now gives \eqref{celllaw} by division, as $(b+x_i)/b\to1$.
Separated lists belong to separate groups in that lemma.
\end{proof}

We will also need an upper bound outside this microscopic scale.
Two Euclidean balls of radius $\rho$ with center separation $s$
have union capacity at least
\begin{equation}\label{pair}
 \kappa_\rho(1+c_0\min(s/r,1))
\end{equation}
for some $c_0>0$. For small $s/r$ the radial estimate just proved
has strictly positive linear term proportional to
$\int(\theta\cdot e)_+\diff\sigma$ for a unit vector $e$.
For $s\ge\epsilon r$ the far side of the second ball contains a
subball of radius $c_\epsilon r$ at distance at least $c_\epsilon r$
from the first. Its equilibrium probability has cross energy with
that of the first ball at most $(1-c'_\epsilon)/\kappa_\rho$, by
the exterior ball potential. Mixing a fraction $\eta$ of the subball
probability into the first gives energy at most
$(1-2c'_\epsilon\eta+O_\epsilon(\eta^2))/\kappa_\rho$. Choose $\eta$
small and use the reciprocal energy characterization.

In particular, adding a vacancy at distance $s\le r$ from one of
$k$ mutually $D$-separated bases at its own deadline gives joint
probability at most
\begin{equation}\label{extra}
 C_k\exp\left(-\sum_{j=1}^k u_{i(j)}-c_1 b s/r\right),
\end{equation}
where $i(j)$ indexes the deadline of base $j$. This follows from
Lemma~\ref{deadlines}, with the chart at that base. For a single
pair and $s\le D$ replace $s/r$ in the last term by $\min(s/r,1)$.
The same bound for that pair holds with $\rho=r$ and a common
$u=a_rt\in[b/2,b]$ in place of the single $u_{i(1)}$.

\subsection{Counting the cells seen by a lattice}

Take a Poisson process of hyperplanes $y\cdot\theta=a$ with intensity
$\beta\diff\sigma(\theta)\diff a$ for $a>0$. Let $Z$ be the closed
cell containing zero. Its probability of containing all the $y_j$ is
exactly \eqref{celllaw}, by excluding the planes that separate some
$y_j$ from zero. Equivalently use signed $a$ with intensity
$(\beta/2)\diff\sigma(\theta)\diff a$, which makes stationarity
apparent. For an invertible matrix $A$ and $c>0$, set
\[
 p_c(A)=\Prob\{cAj\notin Z\text{ for every }j\in\Z^d
                      \text{ lexicographically before }0\}.
\]

\begin{lemma}\label{lattice}
The function $p_c$ is continuous on the invertible matrices, and
\[
 0\le \frac{p_c(A)}{c^d|\det A|}\le\Gamma_d,\qquad
 \lim_{c\downarrow0}\frac{p_c(A)}{c^d|\det A|}=\Gamma_d.
\]
\end{lemma}

\begin{proof}
Finite tests are continuous by inclusion--exclusion in
\eqref{celllaw}. On a compact family of such matrices the tail
for $|j|>n$ is at most $\sum_{|j|>n}\exp(-c_2 c |j|)$ by the
one-point formula. This proves continuity.

The process is locally finite. Every cell is bounded almost surely,
since around each rational point we find enclosing planes with normals
in small cones about the signed coordinate axes, and every open cell
contains a rational point. By general position, precisely $d$ planes
meet at each vertex and a fixed nonzero linear functional almost surely
varies on every edge. Each closed cell has a unique minimizing vertex.
Conversely exactly one incident cell is minimized at a given vertex,
the orthant whose edge rays all increase the functional. By the Poisson
factorial moment formula, the expected number of vertices in a unit
cube is
\[
 \frac{(\beta/2)^d}{d!}\int|\det(\theta_1,\dots,\theta_d)|
                         \prod_{j=1}^d\diff\sigma(\theta_j)=\Gamma_d.
\]
Indeed the determinant changes the intersection location into the
$d$ signed offsets and $d!$ removes ordering.

Independently shift the lattice $cA\Z^d$ uniformly modulo itself.
In each cell hit by the lattice, select its first lattice point in
lexicographic index order. Almost surely no lattice point lies on a
wall. By stationarity and averaging over the shift, the mean number
selected per unit volume is $p_c(A)/(c^d|\det A|)$. Send one unit
from each selection to its cell's minimizing vertex. Expected incoming
and outgoing mass in a unit cube agree by summing over integer translates
and reversing the translations. Thus this intensity is bounded by the
vertex intensity. Each cell contains an interior ball and is therefore
hit by every sufficiently fine translate of the mesh. Dominated
convergence for the vertices in the cube proves the limit.
\end{proof}

\section{Counting regional vacancies}\label{count}

\begin{proof}[Proof of Theorem~\ref{regions}]
Cover $M$ by finitely many images of open cubes under smooth charts
$F_j$ extending past the closed cubes. Assign each point to the first
such image containing it, giving pieces $R_j$ with null boundaries.
For fixed $c>0$ put $h=cr/b$. For each $A_i\cap R_j$ use the
coordinate grid $h\Z^d$ inside its preimage (the inner mesh), or
include also the grid points within $\sqrt d\, h$ of this preimage
(the outer mesh). The outer mesh is a $C_0h$-net of $A_i$ for a
fixed chart constant $C_0$. Keep labels for coincidences. Each mesh
has $O(h^{-d})$ sites and at most $C(1+s/h)^d$ in any ball of
radius $s$ by the chart bounds.

Use deadline $t_i$ for the labels of $A_i$ and radius $\rho$ as
in \eqref{ui}. Order the labels within each region by chart and
then lexicographically. A representative is a vacant site with no
earlier vacant site of that region within distance $r$. A region
has a vacancy exactly when it has a representative, since the first
vacancy always qualifies.

Call a site interior if farther than $2r$ from every chart-piece
and region boundary and farther than $2r^{1/2}$ from $p$. The other
sites number $o(h^{-d})$ uniformly in $p$. Indeed their grid cubes
lie in shrinking neighborhoods of a finite union of closed null sets
or in a ball of radius $O(r^{1/2})$ about $p$. By \eqref{root},
\begin{equation}\label{balance}
 h^{-d}e^{-u_i}\longrightarrow
       \frac{e^{-x_i+\beta\zeta}}{c^d V\Gamma_d}.
\end{equation}
Thus Lemma~\ref{deadlines} bounds the chance of any noninterior
vacancy by $o(1)$. Count only interior representatives, keeping
their tests against the full mesh.

Consider an ordered tuple of $k$ distinct interior labels $z_l$,
with region indices $i(l)$, first assuming all separations exceed
$D$. Write $A(z)$ for the chart differential at the coordinate
of $z$ in a local orthonormal frame. Nearby sites are in the same
piece and region. For fixed integer offset $j$, the displacement
in normal coordinates in units of $r/b$ is $cA(z)j+o(1)$ uniformly.
Temporarily test the exclusion of earlier vacancies only for
$|j|\le n$. By Lemmas~\ref{deadlines} and \ref{local} and finite
inclusion--exclusion, the probability of all $k$ truncated
representatives, divided by $\prod_l e^{-u_{i(l)}}$, equals the
product of the corresponding finite lattice test probabilities
up to $o(1)$. By \eqref{extra} and the chart bounds the error in
this ratio from the omitted tests is at most
$C_k\sum_{|j|>n}\exp(-c_3c|j|)$. Letting $n\to\infty$ thus gives
the full representative probability
\begin{equation}\label{rep}
 \left(\prod_{l=1}^k e^{-u_{i(l)}}\right)
 \left(\prod_{l=1}^k p_c(A(z_l))+o(1)\right).
\end{equation}

For the remaining tuples join labels within distance $D$. A pair
within distance $r$ cannot both qualify, by the ordering within
one region and the interior restriction across regions. Otherwise
if there are $q<k$ connected groups, at least one contains a pair
more than $r$ apart. The groups have diameter at most $kD$.
By \eqref{pair} the sum of their capacities exceeds
$(q+\delta)\kappa_\rho$ for fixed $\delta>0$ and small $r$. Here
normal coordinates distort distances by $1+O(D^2)$. Require all
targets to be avoided only to the earliest deadline. By
Lemma~\ref{deadlines} the probability is at most
$C_k e^{-(q+\delta)b}$. Choosing one anchor per group and placing
the remaining sites along spanning trees gives at most
\[
 C_k h^{-dq}(1+D/h)^{d(k-q)}
\]
tuples. Their total contribution vanishes by \eqref{balance},
since $D/h$ grows only polynomially in $L$.

The omitted diagonals also have negligible weight in the product
sums in \eqref{rep}, since any close pair costs a fraction
$O((D+h)^d)$ of the total mesh bound. The Riemann sums over the
pieces converge by boundary nullity and Lemma~\ref{lattice}.
Consequently the $k$th factorial moment of the total interior
representative count tends to $\Lambda^k$, where
\[
 \Lambda=\sum_i \frac{e^{-x_i+\beta\zeta}}{c^dV\Gamma_d}
 \sum_j\int_{F_j^{-1}(A_i\cap R_j)}
           p_c(A(F_j(y)))\diff y .
\]
The two Bonferroni bounds of successive orders and then passage
to infinite order give a zero-count limit $e^{-\Lambda}$, uniformly
in $p$. By Lemma~\ref{lattice} and the volume Jacobian $|\det A(z)|$,
as $c\downarrow0$ we have $\Lambda\to\sum_i w_i e^{-x_i+\beta\zeta}$
also when $\zeta$ tends to a fixed value.

Coverage of all regions at their deadlines implies coverage of the
inner meshes at radius $r$. Coverage of the outer meshes at
$r-C_0h$ implies coverage of all regions at radius $r$. With
$\zeta=0$ and $\zeta=C_0c$ respectively, both bounds give
\eqref{reglimit} as $c\downarrow0$. This proves the closed case.
The open clock lies between the closed clocks at $r$ and $r(1-r)$.
The relative speed change is $O(r)$ and the center change is $o(1)$,
so the same joint limit follows by continuity.
\end{proof}

\section{The winning region and the particle}

\begin{proof}[Proof of Theorem~\ref{locations}]
Take a finite partition into continuity sets of positive volume.
The limiting regional clocks from Theorem~\ref{regions}, after
negation and exponentiation, are independent exponentials with
rates $w_i$. The density that their minimum occurs at time $t$ in
coordinate $i$ is $w_i e^{-t}$ for $t>0$. Hence the index of the
largest limiting clock has probabilities $w_i$ and is independent
of the maximum. Ties have probability zero in the limit. The gap
between the largest two normalized clocks therefore exceeds any
random $o_{\Prob_p}(1)$ error with probability tending to one.
In particular a center satisfying \eqref{lag} belongs to the winning
region with probability tending to one.

Such a center exists for closed balls. For each fixed path the closed
sausage at time $t$ is precisely $\{y:H_r(y)\le t\}$. Thus $H_r$
is lower semicontinuous in $y$, and a fixed countable dense subset
has the same supremum. Take its first point with hitting time
greater than $C_r-1$, making an arbitrary choice on the null event
of infinite coverage time. This gives a measurable selection since
the tests are countable. The same selection works for open balls.
Indeed the two centered clocks are ordered on the same path and
converge to the same continuous law. Their difference tends to zero
in probability, since in every joint subsequential limit the ordered
variables have identical marginals and so agree almost surely.
The open hit of the selected center occurs no earlier than the
closed hit.

For the particle itself, suppose region $A_i$ wins strictly and
write $C=C_r$. At times $s<C$ tending up to $C$ and exceeding the
other clocks, some center in $A_i$ is still unhit. At every $t>C$
that center has been hit, so for some $u\in(s,t]$ the distance
from $X(u)$ to $A_i$ is at most $r$. Taking $s\uparrow C$ and
$t\downarrow C$ proves $\dist(X(C),A_i)\le r$ by continuity, in
either convention.

Finally take partitions of arbitrarily small diameter $\epsilon$.
For instance use a finite $\epsilon/3$-net of distinct sites and
assign to the nearest, breaking ties in a fixed order. Each cell has
interior, and for $\epsilon$ below the injectivity radius its boundary
is null because at an equidistant nearest point the two squared
distance functions have different gradients. Replace the location
by a fixed point of the winning cell. The error in distance is at
most $\epsilon+r$ with probability tending to one. For each fixed
partition the replacement has the asserted joint limit with $U$
rounded to the same cell representatives, by the exponential race.
Testing bounded Lipschitz functions and then sending $\epsilon$ to
zero gives the claim.
\end{proof}

\section{Uniform bounds on the two tails}

\begin{proof}[Proof of Theorem~\ref{moments}]
For the right tail use the outer mesh of $M$ with $h=r/b$ and
radius $r-(C_0+1)h$. Full mesh coverage implies even strict coverage
at radius $r$. By the one-ball estimate after \eqref{comparison},
$\lambda_K\ge a_r(1-C/b)$ for each reduced ball. Using
\eqref{single}, the union bound and \eqref{root}, for $s\ge0$ we get
\[
 \Prob_p(T_r>s)\le C h^{-d}e^{-(1-C/b)(b+s)}
                   \le C' e^{-s/2}.
\]

For the left tail it suffices to treat closed balls. Here $c=1$, $\zeta=0$ and $h=r/b$. At time
$t=(b-s)/a_r$ with $0\le s\le b/2$, count \emph{all} vacant sites
of the same mesh at radius $r$, discarding sites within $r^{1/2}$
of the start. Write $N$ for this count and $u=b-s$. The mesh has
order $h^{-d}$ retained sites, so Lemma~\ref{deadlines} gives
\[
 \E_p N\asymp h^{-d}e^{-u}\asymp e^s.
\]
For a given $B>0$, take $J$ as in that lemma. Beyond distance $D$
pair probabilities equal products of marginals times
$1+O(L^{-B})$. Within distance $r$ the sum of pair probabilities
per anchor is bounded, using \eqref{extra} in shells of width $h$,
by
\[
 C e^{-u}\sum_{n\ge0}(1+n)^d e^{-c_1 n}.
\]
This includes coincident labels. Between $r$ and $D$ the bound per
anchor is $C e^{-u}(1+D/h)^d e^{-c_1 b}=o(e^{-u})$.
Consequently
\[
 \Var_p N\le C\E_p N+C_B L^{-B}(\E_p N)^2,\qquad
 \Prob_p(T_r\le-s)\le\Prob_p(N=0)\le C e^{-s}+C_B L^{-B}.
\]
For $b/2<s\le b$ use the bound at $b/2$ by monotonicity. Beyond
$b$ the event is impossible. Integrating the two tails against
$q s^{q-1}$, the error from $L^{-B}$ is $O(b^q L^{-B})=o(1)$ for
$B>q$. Thus Theorem~\ref{regions} gives the claimed absolute moments
and convergence of the signed mean. Finally $e^{-G}$ is a unit
exponential, so $\E e^{tG}=\Gamma(1-t)$ for $t<1$. The first two
derivatives of its logarithm at zero give $\gamma_{\mathrm E}$ and
$\pi^2/6$.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proofs cover the regional, terminal and moment laws for
both conventions. They assume a continuous Feller Markov family
whose free heat operators agree on continuous tests with those
of the closed Riemannian energy. They do not construct the process
or identify it with a coordinate stochastic differential equation.
Lean derives its finite mesh estimates from free heat flow. Its
verification concerns the theorem statements and does not certify
this particular Green kernel derivation. The
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/84eea0b5762164aa5a7fefc739f0cfbc9d16c3aa/formalization/S0003-SCOPE.md}{formalization notes}
give the statements and replay instructions for all 574 local
modules.

The radial argument in the proof of the capacity expansion follows
requirebuzz~\cite[\S2]{RB} as indicated there.

\kiwideclarations{Archive}{the three theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}


\begin{references}
\bibitem{Belius}
D.~Belius, Gumbel fluctuations for cover times in the discrete torus,
\emph{Probab. Theory Related Fields} \textbf{157} (2013), 635--689. \doiref{10.1007/s00440-012-0467-7}. Pinpoints in
\arxivref{1202.0190v2}.

\bibitem{Dembo}
A.~Dembo, Favorite points, cover times and fractals, in
\emph{Lectures on Probability Theory and Statistics},
Lecture Notes in Math. \textbf{1869}, Springer, 2005.
\doiref{10.1007/11429579_1}.

\bibitem{DPR}
A.~Dembo, Y.~Peres and J.~Rosen, Brownian motion on compact manifolds:
cover time and late points, \emph{Electron. J. Probab.}
\textbf{8} (2003), paper 15. \doiref{10.1214/EJP.v8-139}.

\bibitem{FOT}
M.~Fukushima, Y.~Oshima and M.~Takeda, \emph{Dirichlet Forms and
Symmetric Markov Processes}, second revised and extended edition,
De Gruyter, 2011. \doiref{10.1515/9783110218091}.

\bibitem{GH}
J.~Goodman and F.~den Hollander, Extremal geometry of a Brownian
porous medium, \emph{Probab. Theory Related Fields} \textbf{160} (2014), 127--174. \doiref{10.1007/s00440-013-0525-9}. Pinpoints in \arxivref{1211.3630v2}.

\bibitem{RB}
requirebuzz, Second-order Brownian cover times in dimensions three
and higher, \href{https://github.com/requirebuzz/requirebuzz.github.io/blob/5153cc66b4561e4bddf8a3b2ed863465736a837d/brownian-cover-times-v1.tex}{manuscript dated 17 December 2026}.
\href{https://hexagonmath.org/abs/2612.08682v1}{Hexagon 2612.08682v1}.

\bibitem{Original}
A.~V\'azquez Velasco, Brownian continuum cover time,
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a0ea905c7419b236b1056bbcfd891b3dca9d37f7/research/major-open-problems-2026-12-16/probability/dembo-brownian-continuum-cover-time-gumbel.md}{global}
and
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/8103fe40fc7c323132fab848a9a0e3276b3d8fce/research/major-open-problems-2026-12-16/probability/dembo-brownian-continuum-cover-spatial-extremes.md}{spatial notes},
GitHub, 19 December 2026.

\bibitem{BHT}
N.~Berestycki, J.~Hermon and L.~Teyssier, On the universality of fluctuations for the cover time, \arxivref{2202.02255v4}.
\bibitem{LS}
O.~Louidor and S.~Saglietti, A limit in law for the cover time and last visited vertex of wired planar domains, \arxivref{2602.21277v1}.
\bibitem{DRZ}
A.~Dembo, J.~Rosen and O.~Zeitouni, Limit law for Brownian cover time of the two dimensional torus, \arxivref{2610.03555v2}.

\bibitem{Matuzas}
J.~Matuzas, The last uncovered patches of Brownian motion on a closed surface, version~1, Zenodo, 29 December 2026. \doiref{10.5281/zenodo.25752567}.

\bibitem{Schubr}
S.~Schubr, Cover times for Poisson cylinders and coverage by moving balls, version~1, Zenodo, 2 January 2027. \doiref{10.5281/zenodo.25904471}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop}, version 3.0.0,
Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
\end{document}